%% file: main.tex
\documentclass[11pt]{article}
\input{manuscript-style}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\N}{\mathcal N}

\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\go}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\prooflink}[1]{\hyperref[#1]{proof}}
\newcommand{\F}{\mathrm F}
\newcommand{\one}{\mathbf 1}
\newcommand{\HH}{\mathcal H}

\newcommand{\B}{\mathcal B}
\newcommand{\Smat}{\mathbb S}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dist}{\operatorname{dist}}
\title{Sharp minimax limits for integrated covariance\\and the cost of quadratic estimation}
\author{Eren Ercan\\[-2pt]\small\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{}
\hypersetup{pdftitle={Sharp minimax limits for integrated covariance and the cost of quadratic estimation}}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
For a continuous martingale with bounded covariance rate we determine the limiting minimax squared risk for integrated covariance. When the ratio of the measurement error range to $n^{3/5}$ tends to a positive or infinite limit, the risk is asymptotic to a constant times $n^{-2/5}$. With i.i.d.\ Gaussian errors of known variance and arbitrary dependence on the price the exponent becomes $1/3$. Matching variational formulas identify the constants in every fixed dimension. The limits persist with arbitrary additive trends in a known subspace of dimension $o(n^{1/5})$ and $o(n^{1/6})$, respectively.

In one dimension nonlinear estimators strictly improve on every quadratic estimator in each model. For unrestricted range, allowing the error covariance to depend on the price raises the minimax risk by over $35\%$ above even the best quadratic risk for independent noise. A clipped spectral contrast gives an explicit improvement in both models. We characterize when a linear estimate is minimax in a Gaussian location problem with a compact convex symmetric nuisance set.
\end{abstract}
\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{\vskip1pt\noindent\def\numberline##1{\makebox[1.8em][l]{##1}}\textbf{#1}\nobreak\leaders\hbox to .72em{\hss.\hss}\hfill\nobreak\makebox[1.6em][r]{#2}\par}
\makeatother
\small\tableofcontents
\endgroup
\vspace{-.45em}\clearpage\section*{Results}\vspace{-.3em}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.275\linewidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
Observation or restriction & Conclusion & Statement and proof\\
\midrule
Range $q$ of level errors & Sharp risk for $q/n^{3/5}\to\lambda\in(0,\infty]$ & \go{th:limits}, \hyperref[pr:upper]{upper}, \hyperref[pr:fifth]{lower}\\[3pt]
Known Gaussian law & Sharp risk under arbitrary coupling & \go{th:limits}, \hyperref[pr:upper]{upper}, \hyperref[pr:sixth]{lower}\\[3pt]
Unknown trend & Same limits after projection & \go{th:trend}, \prooflink{pr:trend}\\[3pt]
Integrated variance & Strict order of four minimax risks & \go{th:order}, \prooflink{pr:order}\\[3pt]
Quadratic estimates & Dual formula and two thresholds & \go{th:quadratic}, \hyperref[pr:dual]{duality}, \hyperref[pr:values]{values}\\[3pt]
Gaussian observations & When linear estimates are minimax & \go{th:general}, \prooflink{pr:general}, \go{prop:pair}\\[3pt]
Infinite range & Nonlinear estimate in $O(n\log n)$ time & \go{th:clip}, \prooflink{pr:clip}\\
\bottomrule
\end{tabularx}
\normalsize
\medskip

\section{The price of dependence}\label{sec:start}

A variance estimate formed by adding weighted products of returns has two sources of error. The price fluctuates even when its variance rate is constant. Measurement errors can shift the mean of every product used in the estimate. We study the scale at which an unknown shift costs as much as the fluctuation. Two questions then arise. How much can one gain by departing from quadratic estimates? How much does it cost if the shift can follow the fluctuation?

Let $M$ be a continuous $d$-dimensional martingale on $[0,1]$ with
$0\preceq d[M]_s/ds\preceq I$ and absolutely continuous bracket. On the regular grid of $n$ intervals observe the scaled returns
\[
       Y_i=\sqrt n\big(M_{i/n}-M_{(i-1)/n}+e_i-e_{i-1}\big),
       \qquad 1\le i\le n .
\]
The target is the matrix $V=[M]_1$. Write $R_n$ for the infimum over all estimates of the supremum of $\E\|\widehat V-V\|_*^2$, for any fixed norm on the space $\Smat_d$ of real symmetric matrices. The dimension and the error scale $\eta>0$ are fixed. We use two pairs of experiments.

\paragraph{Unknown covariance.}
In the first experiment $e=(e_0,\ldots,e_n)$ is a centred Gaussian vector independent of $M$. Its covariance $E$ satisfies
\begin{equation}\label{eq:band}
        0\preceq E\preceq\eta^2 I,\qquad E_{uv}=0\quad (|u-v|>q_n)
\end{equation}
in $d$ by $d$ blocks. In the second experiment the conditional law given the price can be centred Gaussian with any covariance satisfying \eqref{eq:band}. We allow further enlargements below. Assume $q_n/n^{3/5}\to\lambda\in(0,\infty]$. The case $\lambda=\infty$ includes a completely unrestricted range.

\paragraph{Known error law.}
In both experiments $e\sim\N(0,\eta^2 I)$. In the first, the price and the errors are jointly Gaussian. In the second, the coupling of the price and the errors is arbitrary. We take $\lambda=\infty$ here. The martingale condition refers to the price filtration before the errors are included. No causality condition is imposed on the coupling.

\paragraph{Why two exponents occur.}
Write $h$ for a time scale in grid steps. There are about $m=n/h$ modes at frequencies of order $1/h$ or less. Their mean energy fluctuates on scale $\delta=m^{-1/2}$. A first difference multiplies the amplitude of level noise near frequency $x/h$ by about $x/h$. Conditionally centred noise contributes energy of order $nx^2/h^2$. A coupling can also contribute a cross term of order $\sqrt n\,x/h$. Equating the respective coefficients to $\delta$ gives the scales in Table~\ref{tab:scales}. The constant $c$ is the radius of the remaining uncertainty after centring the energy or cross term.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
Error model & $h$ & $m$ & $\delta$ & $r$ & $c$\\
\midrule
Unknown covariance & $n^{3/5}$ & $n^{2/5}$ & $n^{-1/5}$ & 2 & $\eta^2/2$\\
Known error law & $n^{2/3}$ & $n^{1/3}$ & $n^{-1/6}$ & 1 & $2\eta$\\
\bottomrule
\end{tabular}
\caption{The perturbation at rescaled frequency $x$ has operator norm at most $c x^r$ in units of the statistical error.}\label{tab:scales}
\end{table}

\subsection*{The constants}

Put $d\nu=dx/(2\pi)$ on $(0,\infty)$ and let $\HH=L^2(\nu;\Smat_d)$ with the Frobenius inner product on matrices. Let $\B$ consist of even real symmetric matrix functions $F$ on $\R$ with $\|F(x)\|_{\op}\le c$ almost everywhere. For finite $\lambda$ require also
\[
      \operatorname{supp}\widehat F\subset[-\lambda,\lambda],
      \qquad \widehat f(s)=\int_{\R} e^{-isx} f(x)\,dx
\]
in the sense of distributions. An observation with target $t\in\Smat_d$ consists of white noise with a shift,
\begin{equation}\label{eq:game}
  Z(f)= W(f)+\int \tr\!\big(f(x)(t+x^r F(x))\big)\,d\nu(x).
\end{equation}
Here $W$ is a centred Gaussian process with covariance $\pair{f}{g}_{\HH}$. We use smooth even compactly supported tests restricted to the positive half-line. In the \emph{fixed} problem $F$ is deterministic. In the \emph{adaptive} problem take the supremum over all joint laws of $(W,F)$ having the stated white noise marginal and $F\in\B$. The parameter $t$ is fixed in taking each risk.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[PaleBlue,rounded corners=3pt] (0,0) rectangle (7.52,5.45);
\fill[PaleTeal,rounded corners=3pt] (7.78,0) rectangle (15.5,5.45);
\node[anchor=west,text=Ink,font=\small\bfseries] at (.19,5.04) {What a shift can conceal};
\node[anchor=west,text=Ink,font=\small\bfseries] at (7.96,5.04) {What a contrast can reveal};
\begin{scope}[shift={(.82,1.56)}]
\clip (0,-.012) rectangle (6.28,3.13);
\fill[Blue!14] plot[domain=0:5.9,samples=60] (\x,{1.62-.18*\x*\x}) -- plot[domain=5.9:0,samples=60] (\x,{1.62+.18*\x*\x}) -- cycle;
\draw[Blue,thin] plot[domain=0:3.49,samples=55] (\x,{1.62-.18*\x*\x});
\draw[Blue,thin] plot[domain=0:3,samples=50] (\x,{1.62+.18*\x*\x});
\draw[dashed,Blue] (0,1.62)--(6,1.62);
\fill[Teal!25] (0,0)--(0,1.62) --plot[domain=0:3,samples=50] (\x,{1.62-.18*\x*\x})--cycle;
\draw[very thick,Teal] plot[domain=0:3,samples=50] (\x,{1.62-.18*\x*\x}) --(5.95,0);
\end{scope}
\draw[Ink,->] (.82,1.18)--(.82,4.6);
\draw[Ink,->] (.68,1.56)--(7.14,1.56) node[right] {$x$};
\node at (.51,3.18) {$t$};
\node[font=\small,text=Blue] at (5.02,4.09) {$t-cx^2\ \le g\le\ t+cx^2$};
\node[font=\small,text=Teal] at (5.36,2.57) {$g=(t-cx^2)_+$};
\draw[->,Teal] (4.18,2.52)--(3.2,2.22);
\draw[Ink] (3.82,1.49)--(3.82,1.64);
\node[below] at (3.82,1.49) {$\sqrt{t/c}$};
\node[font=\footnotesize] at (3.77,.47) {Only the low frequencies must move.};
\begin{scope}[shift={(11.62,2.82)}]
\fill[Teal!14] (-3.18,-.73) rectangle (3.21,.73);
\draw[densely dashed,Teal] (-3.18,.73)--(3.21,.73) (-3.18,-.73)--(3.21,-.73);
\draw[Ink,->] (-3.2,0)--(3.32,0);
\draw[Ink,->] (0,-1.66)--(0,1.85);
\draw[Blue,thick,dashed] (-2.94,-1.66)--(2.94,1.66);
\draw[Teal,very thick] (-2.94,-.73)--(-1.29,-.73)--(1.29,.73)--(2.94,.73);
\draw[->,Rust,thick] (2.65,1.43)--(2.65,.77);
\draw[->,Rust,thick] (-2.65,-1.43)--(-2.65,-.77);
\node[anchor=east,font=\footnotesize,text=Blue] at (-.1,1.33) {linear response};
\node[anchor=west,font=\footnotesize,text=Teal] at (.12,-1.35) {clipped response};
\node[font=\footnotesize,anchor=east] at (3.24,-.26) {contrast};
\end{scope}
\node[font=\footnotesize] at (11.64,.47) {The unknown mean of a contrast is bounded.};
\end{tikzpicture}
\caption{Left, a positive variance shift $t$ with $r=2$ and unrestricted range. Choosing the nearest point to zero at each frequency minimizes the visible energy $\|g\|_{\HH}^2$. Right, a contrast has zero response to $t$. Its extreme values reveal part of the fluctuation of a linear estimate. A tail correction improves the worst risk even when the perturbation depends on the fluctuation (Sections~\ref{sec:strict} and \ref{sec:clip}).}\label{fig:contrast}
\end{figure}

Fix a scalar test $\psi$ with $\int\psi\,d\nu=1$. Write $A=Z(\psi)$ for the matrix defined by $\tr(HA)=Z(\psi H)$ for all $H\in\Smat_d$. A contrast is a test with integral zero. Define $C_{\rm f}$ and $C_{\rm a}$ in the fixed and adaptive problems by
\begin{equation}\label{eq:bounded}
  C=\inf_{f_1,\ldots,f_p,b}\ \sup\ \E\|A+b(Z(f_1),\ldots,Z(f_p))-t\|_*^2 ,
\end{equation}
where $p$ is finite, the $f_i$ are contrasts, and $b$ is bounded and continuous. The error is invariant under shifts of $t$. Truncation permits linear terms in $b$ by uniform Gaussian tail bounds. In particular the choice of $\psi$ is immaterial.

\begin{maintheorem}\label{th:limits}
For each row of Table~\ref{tab:scales}, in the order of the two experiments,
\[
               \lim_{n\to\infty}mR_n=C_{\rm f},
       \qquad  \lim_{n\to\infty}mR_n=C_{\rm a}.
\]
The constants are finite and positive. Each is also the minimax risk over all measurable procedures in \eqref{eq:game} and the supremum of finite Bayes risks in Lemma~\ref{lem:finite} below.

In the unknown covariance problem the second limit persists if the errors are terminal values of a continuous martingale started from zero after observing the price, with terminal bracket satisfying \eqref{eq:band} almost surely. It also holds for errors satisfying
\begin{equation}\label{eq:mgf}
        \E[\exp(u^\top e)\mid M]\le\exp(\eta^2\|u\|^2/2)
        \qquad\text{for all deterministic }u
\end{equation}
with conditional independence between sets of times at distance greater than $q_n$ for finite $\lambda$. For $\lambda=\infty$ condition \eqref{eq:mgf} alone suffices. In the known law problem the second limit persists if we require only the unconditional version of \eqref{eq:mgf}.
\end{maintheorem}

For finite $\lambda$ the experiments with conditional independence or with a conditional Gaussian law have the same lower examples. In these examples the conditional covariance is stationary on the grid. Allowing arbitrary changes within the record therefore costs nothing further at first order.

\subsection*{A strict comparison}

From here on, scalar risk means squared error. Write $R_n^{(2)}$ for the infimum restricted to polynomials of degree at most two in the entire return vector, with deterministic coefficients. Put $\kappa=\sqrt{2/\pi}$. For $0\le k<1$ let
\[
 L_k(s,b)=(s^2+2ksb+b^2)^{1/2},\qquad
 D_k(a)=\max_{\substack{s,b\ge0\\L_k(s,b)\le1}}(as+b).
\]
For scalar tests $w$ put $B(w)=\sup_{F\in\B}|\int wx^rF\,d\nu|$. Define
\[
 Q_k=\inf_{\int w\,d\nu=1} L_k(\|w\|_{\HH}, B(w))^2
\]
over smooth even compactly supported tests. The term $2\kappa s b$ is the cost of choosing the sign of a bias $b$ after observing a centred Gaussian fluctuation of standard deviation $s$.

\begin{maintheorem}\label{th:order}
In one dimension, for either row of Table~\ref{tab:scales}, the four limiting risks satisfy
\begin{equation}\label{eq:chain}
                0<C_{\rm f}<Q_0<C_{\rm a}<Q_\kappa .
\end{equation}
In the first and second experiments respectively, $mR_n^{(2)}$ tends to $Q_0$ and $Q_\kappa$. In particular, even with a known Gaussian law for the errors, allowing non-Gaussian couplings raises the minimax constant strictly above that of the best quadratic estimate under joint Gaussianity.
\end{maintheorem}

\begin{maintheorem}\label{th:quadratic}
For $k=0,\kappa$ one has
\begin{equation}\label{eq:dual}
 Q_k=\max_{\substack{t\in\R,\ F\in\B\\g=t+x^r F\in\HH}}
             \frac{t^2}{D_k(\|g\|_{\HH})^2}.
\end{equation}
For infinite range let $y>0$ solve $2ry^2+(2r-1)ky=1$, put $A_r=4\pi(r+1)/(2r+1)$ and choose $l$ by $c l^{r+1/2}=(2r+1)\sqrt{A_r}\, y$. Then
\begin{equation}\label{eq:infinite}
       Q_k=\frac{A_r}{l}(1+2ky+y^2).
\end{equation}
For finite $\lambda$ put $T=\lambda^5/c^2$. Then
\begin{align}
 Q_0 &\le 4\lambda\left(1-\frac{T}{9(1+T/5)}\right)
       &&\text{with equality precisely for }T\le 105/4,\label{eq:fixed}\\
 Q_\kappa &\le 4\lambda
       &&\text{with equality precisely for }T\le 9\kappa^2.\label{eq:adaptive}
\end{align}
\end{maintheorem}

For example, at $\eta=1$ and infinite range the first row gives
$Q_0=(15\pi)^{4/5}2^{-2/5}/5$. The gap on each side of $Q_0$ is a comparison of leading constants. It persists even if the number and the locations of the nonzero coefficients in a quadratic estimate are allowed to change with $n$.

\paragraph{Related work.}
Gloter and Jacod \cite{gj} derive local asymptotic normality for diffusions with measurement errors. Rei{\ss} \cite{reiss} obtains an equivalent white noise model for smooth volatility with independent Gaussian measurement errors. Realized kernels \cite{rk} and the dependent noise estimator of Li, Laeven and Vellekoop \cite{li} address the effect of noise autocovariances. Our nuisance is an entire covariance matrix with a growing range, or a coupling with a prescribed marginal. We compare minimax risks directly, allowing the spot covariance to be random and merely bounded. The geometry of linear estimates in Gaussian noise is central to optimal recovery \cite{donoho}. Here the perturbation of a Gaussian observation can itself depend on the Gaussian noise. This dependence is needed for the middle inequality in \eqref{eq:chain}.

\paragraph{Proof plan.}
Section~\ref{sec:local} approximates the minimax risks by finite Bayes problems. Section~\ref{sec:upper} implements the white noise rules using returns. Sections~\ref{sec:lower} and \ref{sec:law} realize the finite problems with price and measurement errors. Section~\ref{sec:quad} identifies the limit of arbitrary quadratic estimates. Sections~\ref{sec:strict} and \ref{sec:values} prove the strict comparisons and evaluate the constants. Section~\ref{sec:clip} gives an implementable nonlinear estimate.

\section{Finite priors in white noise}\label{sec:local}

The shift $t+x^rF$ need only be locally square integrable. This matters for the lower bound. An observation arbitrarily far out in frequency could identify a parameter without error. We first show how to keep the whole difficulty of the problem in shifts of finite energy.

\begin{lemma}\label{lem:finite}
In either version of \eqref{eq:game}, $C$ is the supremum of Bayes risks of the following experiments. Draw $t$ from a finite prior independently of $W$. Given $t$, choose from a finite list of admissible signals $g_i=t+x^rF_i$ with probabilities $p_i(W)$, and observe $W+g_i$. In the fixed problem the probabilities are constant. In the adaptive problem they may be bounded continuous functions of finitely many white noise coordinates. The lists and probabilities may depend on $t$. One can require $\sup_x\|F_i(x)\|_{\op}<c$ and the following regularity.
\begin{enumerate}[label=(\roman*)]
\item For $r=2$ the signals and the tests defining the probabilities are even Schwartz functions with compact Fourier support. The signals have Fourier support in $(-\lambda,\lambda)$ when $\lambda<\infty$.
\item For $r=1$ the signals vanish above a common finite frequency $L$. On $(0,L]$ the $F_i$ are constant on the intervals of a finite partition, and the probabilities use step functions on that partition.
\end{enumerate}
Only finitely many Gaussian coordinates are needed for the Bayes risk.
\end{lemma}

\begin{proof}\phantomsection\label{pr:finite}
Use a countable family of tests dense on each compact interval in $L^2$, including the entries of the anchor $A$. Approximation on a common compact set recovers every other test in mean square uniformly over $F$ for bounded $t$. Subtracting the appropriate anchor terms gives the same assertion for contrasts without a bound on $t$. We may thus use countably many coordinates.

The ball $\B$ is compact and metrizable in the weak star topology of $L^\infty$. Evenness and the distributional support condition are closed. The joint laws of $(W,F)$ with prescribed first marginal form a compact convex set by tightness. In the fixed problem use the product of the law of $W$ with an arbitrary law on $\B$. For each rule in \eqref{eq:bounded}, at $t=0$ the risk is continuous and affine in this law. Indeed the shifts on the finitely many tests are continuous in $F$, and the errors are bounded by a constant plus the Gaussian part of the anchor. The class of rules is convex, since we can take the union of two lists of contrasts. Hence we may exchange infimum and supremum. To see this directly, if no law gives risk at least $b_0<C$ for every rule, a finite list of rules suffices by compactness. Separating the compact convex set of their risk vectors from $[b_0,\infty)^p$ gives a convex combination of rules with worst risk below $b_0$ by Jensen's inequality.

Fix a law from this argument. Write $U=A-t$ and $D$ for all observed contrasts. Bounded continuous functions of finite lists are dense in $L^2(D)$, so the infimum is $\inf_b\E\|U+b(D)\|_*^2$ over measurable $b$. To remove equivariance give $t$ an independent uniform law on a cube of radius $P$ in matrix coordinates. Change variables from $t$ to $A=t+U$. Restricting $A$ to the cube of radius $P-B$ and $\|U\|_\infty$ to $B$ gives the Bayes lower bound
\[
 (1-B/P)^{d(d+1)/2}\inf_b
      \E\big[\one_{\{\|U\|_\infty\le B\}}\|U+b(D)\|_*^2\big].
\]
Here $\|\cdot\|_\infty$ is the coordinate maximum. After $P\to\infty$ the infima increase to the unrestricted one as $B\to\infty$. Indeed, conditionally on $D$, any bounded ball with positive mass confines the minimizers to a bounded set for all larger truncations. Compactness and monotone convergence then give the assertion, with measurable infima obtained using a countable dense set of decisions. This proves the equality with unrestricted minimax risk and produces priors with bounded $t$.

\paragraph{Localizing the shift.}
Take $a,s\in(0,1)$ close to one. Choose an even Schwartz function $\chi$ with compact Fourier support, $0\le\chi\le1$ and $\chi(0)=1$, by squaring the Fourier transform of a smooth even compactly supported probability density. Write $\chi_R(x)=\chi(x/R)$. The operator
\[
              (Lf)(x)=a\sqrt{s}\,\chi_R(x) f(sx)
\]
has norm at most $a$ on $\HH$. Apply $L$ to the observation by duality and add independent Gaussian noise with covariance $I-LL^*$. The adjoint preserves compact supports. The new noise $W'$ is white, and the new target and perturbation are
\begin{equation}\label{eq:contraction}
 t'=a\sqrt{s}\,t,\qquad
 F'=a\sqrt{s}\left(s^r\chi_R F(s\,\cdot\,)-
                      \frac{1-\chi_R}{x^r}t\right)
 \quad (x>0).
\end{equation}
Extend evenly. The new signal $Lg$ is square integrable. The second term in parentheses has uniform norm $O(R^{-r}\|t\|_{\op})$, so a strict margin remains for large $R$. For finite $\lambda$, $r=2$, the Fourier support is inside $[-s\lambda-O(1/R),s\lambda+O(1/R)]$. Indeed the transform of $(1-\chi_R)/x^2$ has vanishing second derivative outside the support interval for $\widehat\chi_R$ containing zero, and tends to zero at both infinities. The Bayes risk is at least $a^2s$ times the old risk, since this observation can be made from the old one by randomization.

\paragraph{Making the list finite.}
The pair $(t',Lg)$ ranges over a separable metric space with metric given by the sum of the Euclidean and $\HH$ distances. Replace the pair by one of finitely many representatives with expected distance arbitrarily small. We may quantize $t$ first and independently of $W$, then use joint cells within each target cell. To keep the representative target the same throughout such a cell, replace $t$ in \eqref{eq:contraction} by its cell centre before quantizing $F$. The shift changes by at most $\|L1\|_{\HH}$ times the quantization error, using the scalar operator. This step preserves the strict margin for sufficiently fine cells.

The independent noise added in the localization has covariance at least $(1-a^2)I$. Conditional on the original variables the total variation cost of changing a signal by $u\in\HH$ is at most $\|u\|_{\HH}/(2\sqrt{1-a^2})$ by Gaussian translation and Pinsker's inequality. Decisions can be bounded on the bounded parameter set, by replacing decisions outside a sufficiently large ball by zero. Thus these changes cost arbitrarily little in Bayes risk. This independent noise is important when the shift is chosen using $W$.

For finite $\lambda$, bounded band limited functions have bounded derivatives of every order by convolution with a Schwartz kernel whose transform is one on their support. Thus $Lg$ already has the required smoothness. For $r=2$, $\lambda=\infty$, convolve each original $F$ with a nonnegative even band limited Schwartz approximate identity before applying \eqref{eq:contraction}. Local $L^2$ convergence and the tail bound from $\chi_R$ give convergence of the signals in $\HH$. For $r=1$, set $F'=-t'/x$ for $x>L$ with $L$ large and take interval averages of $F'$ on $[0,L]$. The resulting errors in $\HH$ tend to zero and the margin persists.

Finally condition the choice on $(t',W')$. Approximate its conditional probabilities in $L^1$ by continuous functions of finite Gaussian coordinates, projecting back onto the simplex. For $r=2$ the tests in (i) are dense in $\HH$ by Fourier approximation. For $r=1$ enlarge $L$ and refine the partition as necessary, choosing the step approximation of $F'$ after fixing the required probability tests. More explicitly, first approximate the selection probabilities of the finite representatives, then change their signals using the independent noise bound with the original selections. Replacing the selections by the approximating probabilities under $W'$ costs at most their $L^1$ error. Gaussian coordinates outside the span of the tests and signals are independent and carry no information. This proves the lemma.
\end{proof}

Taking two different bounded targets with finite energy signals gives positive risk by mutual absolute continuity. For instance in the finite range case use small multiples of $\chi_R$ as signals with $R$ large and $F=(\chi_R-1)t/x^2$. Finiteness follows from the anchor alone.

\section{From returns to the white noise estimates}\label{sec:upper}

The statistical fluctuation of a spectral estimate has less variance on a quiet part of the record. It can also have a non-Gaussian law when the covariance rate responds to earlier returns. We shall estimate the missing covariance from the record and add independent noise. The resulting fluctuation has a fixed Gaussian limit. Averaging the decision over the added noise gives a deterministic estimate with at most the same risk.

\subsection{Block sine coefficients}

Take $K=\lfloor m^{1/4}\rfloor$ consecutive blocks of returns of lengths differing by at most one. In a block of length $N-1$ write $J=N/h$ and put
\[
 s_j(k)=\sqrt{2/N}\sin(\pi j k/N),\quad
 c_j(u)=\sqrt{2/N}\cos(\pi j(u+1/2)/N),\quad x_j=\pi j/J
\]
for $1\le j,k<N$, $0\le u<N$. Both systems are orthonormal. With $D$ the first difference on this block, $D^\top s_j=-2\sin(\pi j/(2N))c_j$. Absorb the minus sign into the error coefficients $e_j^c$. Thus the sine coefficients of returns have the form
\[
      Y_j^s=X_j+a_j e_j^c,\qquad
      X_j=s_j^\top(\sqrt n\,\Delta M),\qquad
      a_j=2\sqrt n\sin(\pi j/(2N)).
\]
Within a block suppress its index $b$. For a matrix test $f$ let
\[
     A_b(f)=\frac1{2m}\sum_{j=1}^{N-1}(Y_j^s)^\top f(x_j)Y_j^s,
     \qquad V_b=\int_{\text{block }b}d[M]_s .
\]
Let $A_b^0$ denote the same statistic with $X_j$ alone. All estimates below are uniform in the underlying law. Constants in bounds may depend on a fixed finite test list.

\begin{lemma}\label{lem:fluct}
There are martingale differences $B_b(f)$ in the price filtration such that
\begin{equation}\label{eq:mart}
 \sqrt m\left(A_b^0(f)-\int\tr(fV_b)\,d\nu\right)
                   = B_b(f)+O(m^{-1/2})
\end{equation}
with a pathwise remainder. For a finite list of tests regarded as a vector,
\[
 \E_{b-1}B_b B_b^\top\preceq Q_b,\qquad
 (Q_b)_{il}=\frac{1}{2m}\sum_j\tr(f_i(x_j) f_l(x_j)),\qquad
 \E_{b-1}|B_b|^4=O(K^{-2}),
\]
where $\E_{b-1}$ conditions on the start of the block. In particular $\sum_bQ_b$ tends to the Gram matrix $Q$ in $\HH$.
\end{lemma}
\begin{proof}
For a continuous vector martingale starting at zero with terminal value $X$ and terminal bracket $P\preceq I$, append $(I-P)^{1/2}G$ with $G$ independent standard normal. The sum is standard normal conditionally on the starting field, by the exponential martingale identity applied in each direction. The conditional expectation given the original path of its centred quadratic form with matrix $H$ is $X^\top H X-\tr(HP)$. Jensen's inequality gives joint convex comparison with centred Gaussian quadratic forms for every finite list of matrices. In particular their covariance is bounded by the Gaussian covariance, and their fourth moments by a constant times the square of the Gaussian variance.

Apply this observation to the vector of scaled price increments on the block, as stochastic integrals on disjoint intervals. Its bracket is block diagonal with entries $P_k=n\int_{(k)}d[M]_s\preceq I$. Take $B_b$ to be the compensated forms at scale $\sqrt m$. Orthogonality gives $Q_b$ and the moment bound since $J\asymp m/K$. The compensator before scaling is
\[
       \frac{1}{2mN}\sum_k\tr\!\left(P_k
                \sum_j(1-\cos(2\pi jk/N)) f(x_j)\right).
\]
The nonoscillating sum is $2J\int f\,d\nu+O(1)$. The cosine sum is bounded by $C(1+J(1+J\dist(k/N,\mathbb Z))^{-2})$ by even extension and Poisson summation. The sum over $k$ of this bound is $O(N)$. These errors cost $O(1/m)$, giving \eqref{eq:mart}. The last assertion follows by Riemann sums since $\sum_b N=n+K$.
\end{proof}

\subsection{The perturbation seen by a block estimate}

Define
\begin{equation}\label{eq:noise}
 H_n(f)=\sqrt m\sum_b(A_b(f)-A_b^0(f))
        -\one_{\{r=2\}} c\int x^2\tr f\,d\nu .
\end{equation}

\begin{lemma}\label{lem:noise}
For each finite list the vector of $H_n$ has bounded fourth moments and its distance in probability to
\[
        \left\{\left(\int x^r\tr(f_i F)\,d\nu\right)_i:F\in\B\right\}
\]
tends to zero. In the first experiment of each row one can choose a deterministic approximating vector with error tending to zero in probability.
\end{lemma}
\begin{proof}
On a fixed bounded frequency interval the block cosine projections together have operator norm at most $\sqrt 2$, since a level belongs to at most two blocks. Their number is $O(m)$. There $a_j=\gamma x_j(1+O(h^{-2}))$ with $\gamma=\sqrt\delta$ for $r=2$ and $\gamma=\delta$ for $r=1$.

For $r=2$, conditional centring and the conditional moment bound for linear forms give a cross term of $L^4$ norm $O(\sqrt\delta)$ after scaling. Indeed the squared coefficient norm given the price is bounded by $C\delta m^{-1}\sum_{b,j}|X_j|^2$ over the interval. The terminal bracket assumption gives the same linear form bounds by exponential martingales. The pure error term after scaling equals, up to $o_{L^4}(1)$,
\begin{equation}\label{eq:cosine}
              \frac{1}{2m}\sum_{b,j} (e_j^c)^\top x_j^2 f(x_j)e_j^c .
\end{equation}
In the martingale case replace each outer product by the corresponding compression of $E$ with total $L^2$ error $O(m^{-1/2})$. This follows from the completion in Lemma~\ref{lem:fluct} after scaling by $\eta$, since the combined form has rank $O(m)$ and norm $O(1/m)$. This covers conditional Gaussian errors. Under \eqref{eq:mgf} and finite $\lambda$ use the conditional covariance for $E$. Nonadjacent blocks are conditionally independent eventually since $N/h\to\infty$. Each block contributes $O(1/K)$ in $L^2$ by the fourth moments of individual projections, giving total centred error $O(K^{-1/2})$.

We give the boundary argument that keeps the range restriction on $E$. Denote its block compressions by $E_b$ and put
\begin{equation}\label{eq:avg}
 F_n(x)=\frac{1}{n+K}\sum_b\sum_{u,v=0}^{N-1}
               (E_b-cI)_{uv}\cos((u-v)x/h).
\end{equation}
Evaluation on the complex exponential vector shows that $\|F_n\|_{\op}\le c$. Its Fourier support is contained in $[-q_n/h,q_n/h]$. We claim that \eqref{eq:cosine} after compensation and subtraction of the known centre equals $\int x^2\tr(f F_n)\,d\nu+o(1)$.

For a scalar entry $w=x^2 f_{il}$ compare $\sum_j w(x_j)c_j c_j^\top$ with the Toeplitz matrix $(l_{u-v})$, where
\[
                 l_a=\frac{1}{\pi h}\int_0^\infty w(x)\cos(ax/h)\,dx .
\]
Since $w(0)=0$, the cosine product identity and Poisson summation give the entries
\[
                    \sum_{z\in\mathbb Z}(l_{u-v+2zN}+l_{u+v+1+2zN})
\]
of the first matrix. The difference has Frobenius norm $O(1)$ and trace $O(1)$. Indeed $|l_a|\le C_p h^{-1}(1+|a|/h)^{-p}$ for every $p$, and a reflected corner at distance $a$ has at most $a+1$ entries on its antidiagonal. The direct images at distances at least $N$ satisfy the same bounds after summation. For $w\ge0$ both matrices are positive semidefinite. Compress onto the range of the first, of rank $O(J)$, and its complement. The blocks touching the range have trace norm $O(\sqrt J)$ by the Frobenius bound. The complementary block of the difference has one sign, so the trace bound gives the same estimate there. Splitting $w$ with a smooth majorant $x^2$ times a nonnegative bump gives trace norm $O(\sqrt J)$ for signed $w$ as well. Thus pairing with $E_b-cI$ costs $O(\sum_b\sqrt J/m)=o(1)$. The Toeplitz pairing gives \eqref{eq:avg} with factor $(n+K)/n\to1$, proving the claim. Every weak star limit belongs to $\B$, by testing Fourier support off the limiting interval.

It remains to handle unrestricted sub-Gaussian errors and the cross term when $r=1$. Here is a useful bound for any fixed interval $I_0$ of bounded frequencies and unit vector $v$. With sums over all block modes in $I_0$,
\begin{equation}\label{eq:energy}
   \frac1{2m}\sum(v^\top e_j^c)^2\le \eta^2\nu(I_0)+o_{\Prob}(1),
   \qquad
   \frac1{2m}\sum(v^\top X_j)^2\le \nu(I_0)+o_{\Prob}(1).
\end{equation}
For either projection matrix $P$ taking the indicated scalar coordinates, $\tr(PP^\top)$ is the number of rows and $\|PP^\top\|_{\op}\le2$. Integrating the linear moment bound against an auxiliary Gaussian gives
\[
    \E\exp(z\|Pe\|^2)\le\det(I-2z\eta^2PP^\top)^{-1/2}
\]
for small $z>0$. Expansion of the logarithm gives the first bound by exponential Markov, since the number of rows divided by $2m$ tends to $\nu(I_0)$. The price increments satisfy the linear moment bound with scale one. This proves the second bound, without loss in the leading constant from shared endpoints.

For $r=2$ the positive matrix measures in \eqref{eq:cosine} consequently have all weak limits bounded by $\eta^2 I\,d\nu$. Subtraction of the centre gives $\B$ for infinite range. For $r=1$ the pure error contribution is $O_{L^4}(\delta)$ and the cross measure before multiplication by $x$ is
\[
         \frac1{2m}\sum_{b,j}
             \big(X_j(e_j^c)^\top+e_j^c X_j^\top\big)\,\delta_{x_j}.
\]
Directional Cauchy--Schwarz on each interval gives a bound $2\eta\nu(I_0)+o_{\Prob}(1)$ in absolute value by \eqref{eq:energy}. More explicitly, use a finite net of directions and a finite partition of a compact interval covering all tests. Replace the matrix mass on each cell by its average density clipped in operator norm to the indicated ball, or to $[0,\eta^2 I]$ for the positive measures. The clipping error tends to zero in probability as the net is refined. The test approximation error tends to zero with the mesh by tightness of total variation from \eqref{eq:energy}. Extend the densities evenly. This proves the assertion in probability. All fourth moment bounds used here follow also by summing the individual eighth moment bounds and using Cauchy--Schwarz.

For a jointly Gaussian price and errors, the cross measure tested on a bounded compact test differs from its deterministic expectation by $O_{L^2}(m^{-1/2})$. The joint covariance has bounded norm by the marginal bounds, and the associated form has rank $O(m)$ and norm $O(1/m)$. The independent Gaussian case in the first row already has deterministic $E$ in \eqref{eq:avg}.
\end{proof}

\subsection{Estimating the missing covariance}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:limits}]\phantomsection\label{pr:upper}
Include all coordinates of the anchor in the test list. We first produce observable vectors $\widehat B_b$ for which
\begin{equation}\label{eq:pilot}
       \sum_b \E|\widehat B_b-B_b|^2=o(1).
\end{equation}
Put $P=K^{1/8}$ and $\psi_P(x)=P^{-1}\psi(x/P)$. Estimate $V_b$ by the matrix $\widehat V_b$ obtained by testing $A_b$ against $\psi_P$ in every coordinate. Set
\[
       \widehat B_b(f)=\sqrt m\left(A_b(f)-
                     \int\tr(f\widehat V_b)\,d\nu\right).
\]
For the price part of the pilot, the scaled variance of the compensated form is $O(1/(KP))$ and the scaled diagonal error remains $O(1/\sqrt m)$ by the proof of Lemma~\ref{lem:fluct} with $J$ replaced in the cosine bound by $JP$ and amplitude divided by $P$. For the scaled noise part, $O(JP)$ frequencies contribute with weights $O(1/P)$. In the first row the pure noise has $L^2$ norm $O(P^2/K)$ and the cross term has second moment $O(\delta P/K)$ by conditional centring. In the second row Cauchy--Schwarz gives $L^2$ bounds $O(\delta P^2/K)$ and $O(P/K)$ respectively. The same estimates apply with $P=1$ to the original fixed tests. Thus the left side of \eqref{eq:pilot} is
\[
       O\big(1/P+K/m+P^4/K+\delta P\big)=o(1).
\]

Let $S_n=\sum_b \E_{b-1} B_b B_b^\top$. By \eqref{eq:pilot}, Cauchy--Schwarz and the martingale fourth moment bound,
\[
     \widehat S_n=\sum_b\widehat B_b\widehat B_b^\top
         = S_n+o_{\Prob}(1),\qquad 0\preceq S_n\preceq \sum_b Q_b.
\]
Add an independent standard normal vector multiplied by $(Q-\widehat S_n)_+^{1/2}$ to the vector of scaled observations $\sqrt m\sum_b A_b(f)$ after subtraction of the known centre in \eqref{eq:noise}. The positive part acts on eigenvalues. Replacing this covariance by $\sum_b Q_b-S_n$ costs $o_{\Prob}(1)$. With that replacement the sum of the $B_b$ and the added noise tends in law to $\N(0,Q)$.

For completeness, split the latter Gaussian into $K$ independent Gaussian increments conditionally on the price, each with covariance $(\sum Q_b-S_n)/K$. In any fixed direction the augmented array has deterministic total conditional variance and sum of third absolute moments $O(K^{-1/2})$. For each increment $D$ with conditional variance $v=O(1/K)$ the conditional expectation of $\exp(iD+v/2)$ is $1+O(\E_{\rm past}|D|^3+v^2)$. Telescoping, with accumulated moduli bounded by the exponential of half the total variance, gives the Gaussian characteristic function. This proves the assertion even when $S_n$ has a random limit.

The errors of the scaled tests after subtracting the translation $\sqrt m V$ in the sense of \eqref{eq:game} now have subsequential limits $W(f_i)+\int x^r\tr(f_i F)\,d\nu$. Indeed Lemma~\ref{lem:noise} gives a compact set of possible shifts. Any joint law of a projected Gaussian and such a shift lifts to a law of $(W,F)$ by taking independent orthogonal Gaussian coordinates and a measurable choice of $F$ in each fibre. One may obtain this choice by successively retaining the first closed member of a finite cover of decreasing diameters meeting the preceding compact fibre. In the first experiments the shift is deterministic along a subsequence. The aggregate diagonal error is $O(K/\sqrt m)=o(1)$.

Apply the rule from \eqref{eq:bounded} and divide the output by $\sqrt m$. Translation cancels pathwise, including for random $V$. Fourth moments of the scaled errors are bounded by Lemmas~\ref{lem:fluct} and \ref{lem:noise} and the completion argument on the entire record. Thus the scaled risks have upper limit at most the corresponding worst risk in \eqref{eq:bounded}, along every sequence of underlying laws. Averaging the estimate over the artificial Gaussian preserves this upper bound by convexity. Taking the infimum proves the assertion. For a scalar linear rule with test $w$ this averaging simply removes the added term. Its two worst risks in white noise are $L_0(\|w\|_{\HH},B(w))^2$ and $L_\kappa(\|w\|_{\HH},B(w))^2$ by symmetry of $\B$ and choice of the sign after observing $W(w)$. This also proves both quadratic upper bounds.
\end{proof}

\subsection*{Removing a growing space of trends}
A trend may be large enough to dominate all the observed coefficients. It suffices to remove its possible directions within the frequencies actually used. Projecting the raw returns first could mix in high frequency measurement errors.

\begin{theorem}\label{th:trend}
Replace the scaled returns by $Y+D_n$ with the original joint law of price and errors subject to any of the assumptions of Theorem~\ref{th:limits}. Let $U_n\subset\R^{nd}$ be a known deterministic subspace of dimension $k_n=o(\sqrt m)$. Allow arbitrary dependence and size for the component of $D_n$ in $U_n$ and impose only
\[
 \E\,\dist(D_n,U_n)^4\le a_n,\qquad a_n\to0
\]
for a deterministic nonnegative sequence, using Euclidean distance. The minimax limits of Theorem~\ref{th:limits} and the scalar quadratic limits of Theorem~\ref{th:order} are unchanged. The risk bounds of Theorem~\ref{th:clip} hold after the same projection.
\end{theorem}
\begin{proof}\phantomsection\label{pr:trend}
Zero trend gives all the lower bounds. For any one finite list of tests, take the block sine coordinates through the largest frequency needed for the tests and pilot together. Denote the resulting orthogonal row map by $S$ and write $Z=SY$. With $\Pi$ the orthogonal projection onto $SU_n$, use $(I-\Pi)S(Y+D_n)$ throughout the rule. This projection may couple the blocks.

Every deterministic unit direction of $Z$ has uniformly bounded fourth moment. For the price use the exponential martingale bound. For the errors use their linear moment bound, the factor at most $\sqrt 2$ for block cosine projections and $a_j=O(\sqrt\delta P)=O(1)$ on this range, where $P=K^{1/8}$. Consequently for every deterministic matrix $H$,
\[
 \|Z^\top H Z\|_{L^2}\le C\|H\|_{\rm tr},
 \qquad
 \big\|\,|HZ|\,\big\|_{L^4}\le C\|H\|_{\F}
\]
by singular value decomposition, with trace norm in the first inequality.

Up to fixed constants, each scaled aggregate quadratic statistic has matrix $H/\sqrt m$ with $\|H\|_{\op}=O(1)$ and $\|H\|_{\F}^2=O(m)$. The same bounds hold for the pilot since its $O(mP)$ coefficients are $O(1/P)$. Write $H=\sum_b H_b$ on the disjoint blocks. For $H'= (I-\Pi)H(I-\Pi)$ the difference $H'-H$ has rank at most $2k_n$ and bounded norm, so the change in the aggregate is $O_{L^2}(k_n/\sqrt m)$. Moreover
\[
 \sum_b\|H_b'-H_b\|_{\rm tr}^2
 \le C k_n\sum_b\|H_b\Pi\|_{\F}^2\le C'k_n^2
\]
by symmetry and the disjoint row supports, with the prime denoting the same projection on both sides. Thus the sum of the mean square changes of the scaled block statistics is $o(1)$.

The residual $R=(I-\Pi)SD_n$ has fourth moment of its norm at most $a_n$. Its cross terms with the projected data contribute at most
\[
 \frac{C\sqrt{a_n}}m\sum_b\|H_b\|_{\F}^2=o(1)
\]
to the same sum, by Cauchy--Schwarz. Its squared terms contribute $O(Ka_n/m)$ by the operator bound. The corresponding aggregate estimates use $H$ alone and also vanish. This preserves \eqref{eq:pilot}, the convergence of the added covariance and the scaled observations up to errors tending to zero in mean square. In particular the squared anchor errors remain uniformly integrable. Bounded continuous corrections therefore retain their limits. A projected linear spectral rule remains quadratic. The two averages and block contrasts in Section~\ref{sec:clip} have the same matrix bounds, giving the stated risk guarantees. The cost of projecting an arbitrary subspace is additional.
\end{proof}

For example, a drift $\int_0^\cdot b_s\,ds$ with $b$ taking values in a fixed compact subset of $L^2([0,1];\R^d)$ is allowed in addition to an exact trend. Approximate the compact set uniformly by finite dimensional subspaces of slowly increasing dimension and add their images to $U_n$. The map from $b$ to its scaled grid integrals has norm at most one by Cauchy--Schwarz.

\section{Placing the finite priors on the grid}\label{sec:lower}

For the lower bound we take a Brownian price with constant covariance rate
\[
         V=v I+\delta t,\qquad v=1-\sqrt\delta .
\]
For any finite list this lies strictly between zero and $I$ eventually. In an adaptive experiment a choice made using the price can depend on a fluctuation that is also present in the returns. We keep track of that fluctuation in the likelihood.

\subsection{Gaussian scores and selection}

Here and below a subscript $i$ denotes a candidate signal, including its target. Use a common reference covariance $C_0$ of the returns, and write $Z_0=C_0^{-1/2}Y$. Suppose that for each fixed candidate the covariance of $Z_0$ is $I+\delta A_i$, where the $A_i$ have uniformly bounded operator norms. Let $A_f$ be further bounded symmetric matrices for a finite family of tests. Include $A_{g_i}=A_i$ as indexed members of this family, permitting asymptotically identical copies. Suppose for all pairs that
\begin{equation}\label{eq:gram}
           \frac{\delta^2}{2}\tr(A_f A_l)\longrightarrow
                                  \pair{f}{l}_{\HH}.
\end{equation}
For a vector $z$ put
\[
       S_z(f)=\frac{\delta}{2}(z^\top A_f z-\tr A_f).
\]
Under the reference law the scores converge jointly to $W(f)$ by diagonalization of each linear combination. Indeed the largest summand coefficient is $O(\delta)$ and the sum of squared coefficients is bounded. Taylor expansion of the Gaussian density gives
\begin{equation}\label{eq:LR}
    \log \frac{dP_i}{dP_0}
       = S_{Z_0}(g_i)-\tfrac12\|g_i\|_{\HH}^2+o_{P_0}(1).
\end{equation}
The centred second order term has variance $O(\delta^4\tr A_i^4)=o(1)$ and the remaining deterministic error is $O(\delta^3\|A_i\|_{\op}\tr A_i^2)$. The likelihood ratios have bounded second moments since these moments equal $\det(I-\delta^2 A_i^2)^{-1/2}$.

Let $U$ denote the vector of independent standard Gaussian price increments after standardization, in any orthogonal time coordinates. For selection tests suppose the corresponding latent scores $S_U(f)$ use the same matrices and
\begin{equation}\label{eq:recovery}
       S_U(f)=S_{Z_0}(f)-\pair{f}{g_i}_{\HH}+o_{P_i}(1)
\end{equation}
under the joint fixed candidate construction. In particular this holds if $K_i=\E_i Z_0 U^\top$ has bounded norm and
$\delta\|(K_i-I)A_f\|_{\F}=o(1)$, with $\|\cdot\|_{\F}$ the Frobenius norm. The means differ by $\delta^2\tr(A_f A_i)/2$ and the covariance of the scores is $\delta^2\tr(A_f K_i A_f K_i^\top)/2$. The two variances tend to $\|f\|_{\HH}^2$ by \eqref{eq:gram}, proving the claim.

Under selection with probabilities $p_i(S_U)$, the subprobability measure for choice $i$ consequently has density, up to $o(1)$ in $L^1(P_0)$,
\begin{equation}\label{eq:weighted}
 \frac{dP_i}{dP_0}\ p_i\!\left((S_{Z_0}(f)-\pair{f}{g_i}_{\HH})_f\right).
\end{equation}
This follows by conditioning on the returns and using bounded continuity and tightness. The limit is the likelihood of choice $i$ and observation $W+g_i$ relative to white noise. For each target sum these densities over its list. For a finite prior the Bayes risk is the integral of the pointwise minimum of the prior weighted losses times these densities. With decisions restricted to a bounded ball this minimum is Lipschitz in the density vector and grows at most linearly. Thus convergence in distribution and uniform integrability give convergence of the Bayes risks. The same conclusion holds after perturbing each selected subprobability measure by $o(1)$ in total variation.

\subsection{A banded covariance for each signal}

\begin{proof}[Lower bounds in the first row of Theorem~\ref{th:limits}]\phantomsection\label{pr:fifth}
Use a list from Lemma~\ref{lem:finite} with $r=2$. For an even matrix function $f$ in that lemma form
\[
        H_f(\theta)=\sum_{z\in\mathbb Z} f(h(\theta+2\pi z)).
\]
Its Fourier coefficients are $(2\pi h)^{-1}\widehat f(k/h)$. For a signal $g=t+x^2F$, add the constant $t-H_g(0)$ to $H_g$ and denote the corrected polynomial by $\widetilde H_g$. This correction is $O(h^{-p})$ for every positive integer $p$, deterministically. It keeps the price covariance independent of the choice given $t$. Set
\begin{equation}\label{eq:quotient}
        F_n(\theta)=
        \frac{\widetilde H_g(\theta)-t}{h^2(2-2\cos\theta)} .
\end{equation}
The even trigonometric numerator vanishes at zero. Division by $2-2\cos\theta$ therefore gives a trigonometric polynomial of degree at most $q_n$ eventually, by the strict support condition. Its norm is at most $c$ for large $n$. To see this, on bounded $|h\theta|$ the noncentral images after subtraction at zero are $O(h^{-p}|h\theta|^2)$ by evenness and the second derivative bound. Thus $F_n$ tends to $F(h\theta)$ uniformly there. On $L<|h\theta|\le\pi h$ the quotient is $O(L^{-2})$. Use the strict margin from the lemma.

Let $T_N$ denote the block Toeplitz matrix of size $N$ in time with the displayed symbol. Give the level errors covariance $T_{n+1}(cI+F_n)$, which obeys \eqref{eq:band} by the Fourier quadratic form identity. Since $DT_{n+1}(F_n)D^\top=T_n((2-2\cos\theta)F_n)$, the return covariance for a fixed candidate is
\[
           C_0+\delta T_n(\widetilde H_g),\qquad
           C_0=v I+nc DD^\top\otimes I_d .
\]
Here $D$ in $C_0$ acts only in time. This construction preserves stationarity of each error covariance up to the two ends of the observed grid.

To verify \eqref{eq:gram} write $T_f=T_n(H_f)$, with the correction for signals, and $A_f=C_0^{-1/2}T_f C_0^{-1/2}$. The norms are bounded. The Fourier coefficient formula and Plancherel give
\[
   \frac{\delta^2}{2}\tr(T_f T_l)
    =\frac{\delta^2}{2}\sum_{|k|<n}(n-|k|)
               \tr\!\left(\frac{\widehat f(k/h)\widehat l(k/h)}
                                      {(2\pi h)^2}\right)+o(1)
     \ \longrightarrow\ \pair{f}{l}_{\HH}.
\]
The constants use even extension, $n\delta^2=h$ and $\nu(dx)=dx/(2\pi)$ on the positive half-line.

We check the whitening at the ends of the grid. We claim
\begin{equation}\label{eq:taper}
          \delta\|(C_0^{-1/2}-I)T_f\|_{\F}=o(1).
\end{equation}
Each row has squared norm $O(1/h)$ and neighbouring time rows of the same coordinate have squared difference $O(h^{-3})$, up to the negligible constant correction. Multiply the rows by a taper equal to zero at the two endpoints and increasing to one linearly over $\lceil h\rceil$ rows at each end. The cost in squared Frobenius norm is $O(1)$. For the tapered matrix $T'$ the squared norm of $(D^\top\otimes I_d)T'$ is $O(n/h^3)$. By scalar spectral calculus,
\[
 \delta^2\|(C_0^{-1/2}-I)T'\|_{\F}^2
 \le C\delta^2\big((1-v)^2\|T'\|_{\F}^2+
                         n\|(D^\top\otimes I_d)T'\|_{\F}^2\big)
       =O(\delta+n/h^2).
\]
This goes to zero. Boundedness of $C_0^{-1/2}$ proves \eqref{eq:taper}. It follows that $\delta\|A_f-T_f\|_{\F}\to0$, proving \eqref{eq:gram}. With $K_i=C_0^{-1/2}(I_n\otimes V^{1/2})$, \eqref{eq:taper} also proves \eqref{eq:recovery}.

For the first experiment mix the fixed candidates as a prior. For the second, conditional on $t$, choose the covariance using the probabilities $p_i(S_U)$. A uniform random variable independent of the increments can be read from a standardized Brownian bridge within the first grid interval. Thus the covariance may be a function of the price path and the conditional law given the path is Gaussian. Each such law is also obtained by running a continuous martingale after the price, and satisfies the required conditional independence for separated sets. By \eqref{eq:weighted} the scaled Bayes risks converge to those in Lemma~\ref{lem:finite}, since the rescaled target is $(V-vI)/\delta=t$. Taking their supremum proves the lower bounds.
\end{proof}

\section{Keeping the Gaussian law of all the errors}\label{sec:law}

When $r=1$ the choice changes the cross covariance between price and noise. Selecting a Gaussian coupling by inspecting the price generally changes the marginal distribution of the noise. The following argument changes only the radial part of a Gaussian matrix used to generate the errors. The radius carries the selection information, and the angular part carries almost all the correlation.

\begin{lemma}\label{lem:polar}
Let $U,G$ be independent $k$ by $d$ arrays of independent standard normals, with $d$ fixed and $k\to\infty$. Write $P=U^\top U/k$, $R=G^\top G/k$ and set
\[
                      U'=U P^{-1/2}R^{1/2}.
\]
Conditionally on $P$, $U'$ has independent standard normal entries. Let $\mathcal D$ be any deterministic linear operator on the array, of norm $O(\epsilon)$ for $\epsilon\to0$. The law of $U+\mathcal D(U'-U)$ differs from that of $U$ by $o(1)$ in total variation. The conclusion holds for any fixed number of independent arrays of possibly different growing sizes, with a common bounded continuous weight on their scores $\sqrt{k}(P-I)$ applied to the original arrays on both sides.
\end{lemma}
\begin{proof}\phantomsection\label{pr:polar}
By left orthogonal invariance $U P^{-1/2}/\sqrt{k}$ is uniform on the Stiefel manifold independently of $P$. Combining it with the independent Gram matrix $R$ proves the first assertion.

For the second assertion condition on $G$. Multiply $P^{-1/2}R^{1/2}-I$ by a smooth cutoff equal to one when both matrices are within Frobenius distance $1/4$ of $I$ and zero when either distance exceeds $1/2$. Call the result $H(P,R)$ and set $\Delta(U)=\mathcal D(UH(P,R))$. This changes the map with probability $o(1)$. On its support $\|U\|_{\op}=O(\sqrt k)$, $\|\partial_U P\|_{\op}=O(k^{-1/2})$, and the derivatives of $H$ with respect to $P$ are bounded. Moreover $\E\|H\|_{\F}^2=O(1/k)$ by the Gram second moments. Thus
\begin{equation}\label{eq:polar}
 \|\partial_U\Delta\|_{\op}=O(\epsilon),\qquad
 \E\big(\|\Delta\|_{\F}^2+\|\partial_U\Delta\|_{\F}^2\big)=O(\epsilon^2).
\end{equation}
Indeed, differentiating $U$ in $UH$ contributes at most $C\epsilon^2 k\|H\|_{\F}^2$ to the squared derivative norm. The remaining derivative factors through $\Smat_d$ and has bounded rank.

For small $\epsilon$, $U\mapsto U+\Delta(U)$ is a diffeomorphism by contraction. Its relative entropy with respect to standard Gaussian measure, averaged over $G$, is
\[
 \E\big[\pair{U}{\Delta}_{\F}+\tfrac12\|\Delta\|_{\F}^2
                      -\log\det(I+\partial_U\Delta)\big]=O(\epsilon^2).
\]
Gaussian integration by parts cancels the trace in the log determinant, whose remainder is bounded by a constant times the squared Frobenius norm in \eqref{eq:polar}. Pinsker's inequality and removal of the cutoff prove total variation convergence. The same proof sums over finitely many arrays. Replacing $U$ by its image changes $\sqrt k(P-I)$ by $O_{\Prob}(\epsilon)$ by \eqref{eq:polar}. The scores are tight, so the bounded continuous weights can first be moved to the image at $o(1)$ cost and the unweighted result applied.
\end{proof}

\begin{proof}[Lower bounds in the second row of Theorem~\ref{th:limits}]\phantomsection\label{pr:sixth}
Use the sine and cosine systems of Section~\ref{sec:upper} on the entire record, $N=n+1$. Under a fixed candidate from Lemma~\ref{lem:finite}, generate independent standard Gaussian $d$-vectors $U_j,Z_j$ and set
\begin{equation}\label{eq:coupling}
  Y_j^s= V^{1/2}U_j+\eta a_j G_j,\qquad
  G_j=B_j U_j+(I-B_jB_j^\top)^{1/2}Z_j,
\end{equation}
where the signed cosine coefficients of the errors are $\eta G_j$. Give the unused constant level coefficient an independent $\N(0,\eta^2 I_d)$ law. With $L$ as in the lemma take
\[
 B_j=\begin{cases}
     F_i(x_j)/(2\eta),&x_j\le L,\\
     -\delta t V^{-1/2}/(2\eta a_j),&x_j>L .
 \end{cases}
\]
We may insist on a sufficiently large $L$ in that lemma. All norms are then less than one by the strict margin, monotonicity of $a_j$ and $a_j/\delta\sim x_j$ at bounded frequencies. For $x_j>L$ the cross covariance cancels $\delta t$ identically. On $x_j\le L$ the covariance equals
\[
      (v+\eta^2a_j^2)I+\delta\big(g_i(x_j)+o(1)\big)
\]
uniformly. This follows by adding $\eta a_j(V^{1/2}B_j^\top+B_jV^{1/2})$ to $V+\eta^2a_j^2 I$. The argument allows noncommuting matrices.

Whiten with the diagonal blocks $(v+\eta^2a_j^2)I$. Use the resulting normalized covariance changes divided by $\delta$ for $A_i$ and diagonal blocks $f(x_j)$ for the selection tests. The relation \eqref{eq:gram} follows by Riemann sums with step $\pi h/(n+1)$. The cross covariance $K_i$ tends uniformly to $I$ on the low blocks, so \eqref{eq:recovery} holds there. With constant selection probabilities these are jointly Gaussian price and noise models, proving the first lower bound.

For adaptive selection, group the low $U_j$ in arrays on the partition in Lemma~\ref{lem:finite}. Every array size tends to infinity. The scores used for selection are linear combinations of the centred Gram matrices divided by the square roots of the sizes, with coefficients converging to fixed limits. After selection replace $U_j$ by the corresponding row of $U'$ from Lemma~\ref{lem:polar} \emph{only in the formula for $G_j$}. Use fresh independent arrays in each interval. Conditional on all low Gram matrices and the choice, the low $G_j$ are now independent standard normal vectors. The high ones are independent of those variables and of the choice since the high coefficients depend only on $t$. Consequently the entire error vector has the prescribed product Gaussian law.

For each choice the change in the low observations is obtained by applying the original affine observation map in \eqref{eq:coupling} to
\[
        U_j+(V^{1/2}+\eta a_j B_j)^{-1}\eta a_j B_j(U'_j-U_j).
\]
The operator on the differences has norm $O(\delta)$ uniformly on the low frequencies. Lemma~\ref{lem:polar} therefore proves $o(1)$ total variation error for each selected subprobability measure after integrating over the independent $Z_j$. The convergence of the score coefficients permits the use of fixed continuous weights by tightness. Now \eqref{eq:weighted} and Lemma~\ref{lem:finite} give the second lower bound. The construction has a Brownian price and meets the unconditional moment bound. This finishes Theorem~\ref{th:limits}.
\end{proof}

\section{All quadratic estimates}\label{sec:quad}

We now work in one dimension. A linear estimate in the white noise problem is quadratic in the original observations. To prove optimality within the quadratic class we must also control forms that are far from diagonal in the spectral coordinates.

\subsection{A dual formula}

\begin{proof}[Proof of \eqref{eq:dual}]\phantomsection\label{pr:dual}
For $g=t+x^r F\in\HH$ and a normalized test $w$,
\[
       |t|\le \|w\|_{\HH}\|g\|_{\HH}+B(w)
             \le L_k(\|w\|_{\HH},B(w))D_k(\|g\|_{\HH}).
\]
For the converse, let $\mathcal P$ be the compact convex set of nonnegative pairs $(\alpha,\beta)$ such that $\alpha s+\beta b\le L_k(s,b)$ for all $s,b\ge0$. Its support function on the positive quadrant is $L_k$, by the gradient at each nonzero point. Consider the following compact convex set of linear functionals on the test space, with pointwise convergence:
\[
      w\longmapsto \pair{u}{w}_{\HH}+\beta\int wx^rF\,d\nu,
       \qquad \|u\|_{\HH}\le\alpha,\quad
       (\alpha,\beta)\in\mathcal P,\quad F\in\B .
\]
Compactness uses the weak topology on the Hilbert ball and the weak star topology on $\B$. Convexity follows by averaging the products $\beta F$ with their weights. The support in direction $w$ is $L_k(\|w\|_{\HH},B(w))$. Hence the functional $\rho\int w\,d\nu$ belongs to this set for $\rho=\sqrt{Q_k}$, by separation on finite lists of tests. Here $\rho>0$ by the first inequality applied to a nonzero target of finite energy. Necessarily $\beta>0$, since a nonzero constant is outside $\HH$. Dividing by $\beta$ gives
\[
        g=u/\beta=\rho/\beta-x^r F,\qquad
        D_k(\|g\|_{\HH})\le 1/\beta .
\]
Symmetry of $\B$ gives equality in the dual formula and attainment.
\end{proof}

\subsection{The limit of a general quadratic form}

\begin{lemma}\label{lem:project}
For either model, the lower limits of $mR_n^{(2)}$ in the fixed and adaptive experiments are at least $Q_0$ and $Q_\kappa$ respectively.
\end{lemma}

\begin{proof}\phantomsection\label{pr:project}
Pass to a subsequence of quadratic estimates with bounded scaled worst risk tending to a finite value $R$. Under the common Gaussian reference of the lower bound, their scaled outputs have the form
\[
 T_n=\frac{\widehat V-v}{\delta}
     =a_n+\ell_n^\top Z_0+Z_0^\top H_n Z_0-\tr H_n .
\]
The reference belongs to each model. In particular $a_n,\|\ell_n\|,\|H_n\|_{\F}$ are bounded. The following projection describes the information these forms retain about the score coordinates.

Take a countable family of tests in the score calculation, dense in $\HH$, containing all signals and selection tests used below. For $r=2$ use even Schwartz functions with compact Fourier support for the dense tests, with no bandwidth restriction on the tests themselves. For $r=1$ use compactly supported step functions, augmented by the signals. A diagonal subsequence gives joint convergence of $T_n$ and the scores to $(T,W)$ under the reference. All the joint first moments of $T_n$ times a score converge by bounded fourth moments of Gaussian quadratics. Then
\begin{equation}\label{eq:projection}
                    \E[T\mid W]=a+W(w)
\end{equation}
for some $w\in\HH$ and $a=\lim a_n$. To verify this, let $S$ be a finite linear combination of the scores represented by $A$ as in Section~\ref{sec:lower}. Gaussian integration gives
\[
 \frac{\E[(T_n-a_n)e^{iS}]}{\E e^{iS}}
      =\tr H_n\big((I-i\delta A)^{-1}-I\big)
      =i\delta\tr(H_n A)+o(1).
\]
The error is bounded by $C\delta^2\|H_n\|_{\F}\|A\|_{\op}\|A\|_{\F}=o(1)$. The real covariance $\delta\tr(H_n A)$ tends to $\E[(T-a)W(f)]$ for the corresponding test $f$, a bounded linear functional on $\HH$. Riesz representation and uniqueness of Fourier transforms give \eqref{eq:projection}.

For every finite list of alternatives the selected laws converge with the likelihood weights \eqref{eq:weighted}, jointly with $T_n$. This follows first for bounded continuous losses and then as a lower bound for squared loss by truncation. The weights depend only on $W$, so conditional Jensen in \eqref{eq:projection} bounds the limiting risk below by that of $a+W(w)$ under the same likelihoods. After translating white noise, the resulting inequalities read
\begin{equation}\label{eq:affinelow}
       R\ \ge\
       \E\sum_i p_i(W)
         \big(a+W(w)+\pair{w}{g_i}_{\HH}-t\big)^2 ,
\end{equation}
where the list has a common $t$. For fixed alternatives use a single signal at a time. The countability convention entails no restriction. One may include a countable dense subset of the admissible regular pairs in $\R\times\HH$ and finite lists at zero target, together with the tests of a countable dense family of selection coordinates. After taking limits, bounded continuous weights on any finite subset of these coordinates are available by \eqref{eq:weighted}. For $r=1$ use rational interval endpoints for the step approximations and enlarge the common cutoff before approximating. In particular at target zero the signals can be extended by zero.

Write $s=\|w\|_{\HH}$. By \eqref{eq:affinelow} for both signs of a signal,
\[
            R\ge s^2+(\pair{w}{g}_{\HH}-t)^2
                 \qquad(g=t+x^rF\in\HH).
\]
Indeed arbitrary finite energy pairs are limits of regular ones by the contractions \eqref{eq:contraction} tending strongly to the identity and the subsequent approximations of Lemma~\ref{lem:finite}. Thus
$b=\sup_g|\pair{w}{g}_{\HH}-t|$ is finite. The inequality $|t|\le s\|g\|_{\HH}+b$ proves $R\ge Q_0$ by \eqref{eq:dual}.

For the adaptive risk we need both signs of the bias at the \emph{same} target. The following identity permits this:
\begin{equation}\label{eq:same}
          b=\sup_{x^rF\in\HH,\ F\in\B}
                       |\pair{w}{x^rF}_{\HH}|.
\end{equation}
Indeed $t_R\chi_R$ is an admissible signal of target $t_R$ for $t_R=\epsilon R^r$ with a fixed small $\epsilon>0$ and $R$ large. The bias bound implies $\pair{w}{\chi_R}_{\HH}\to1$. For any admissible $g$, $0<s_0<1$ and sufficiently large $R$,
\[
       \chi_R(g(s_0\,\cdot\,)-t)
        =x^r s_0^r\chi_R F(s_0\,\cdot\,)
\]
is admissible at zero target. Pair with $w$, let $R\to\infty$ and then $s_0\uparrow1$. This proves \eqref{eq:same}. The right hand side can be approximated by regular zero-target pairs by the same localization.

Use \eqref{eq:affinelow} at zero with opposite signals and choose the bias sign to agree with $W(w)$, approximating this selection by continuous probabilities on finite scores. Taking the supremum gives $R\ge a^2+s^2+2\kappa sb+b^2$. Since $|t|\le s\|g\|_{\HH}+b$ for all pairs, \eqref{eq:dual} proves $R\ge Q_\kappa$.
\end{proof}

\section{When is a linear estimate minimax?}\label{sec:strict}

The strict comparison has a general form. Consider a finite or countably infinite sequence
\begin{equation}\label{eq:seq}
                   X=t v+W+b,\qquad t\in\R ,
\end{equation}
where $v$ is a nonzero real sequence, $W$ has the product standard Gaussian law $\gamma$ and $b$ belongs to a nonempty symmetric convex set $K$ compact in the product topology. Use $H=\ell^2$ on these coordinates. For fixed perturbations take a deterministic $b$. For adaptive perturbations allow every joint law of $(W,b)$ with the given marginal $\gamma$. Write $C_{\rm f}, C_{\rm a}$ for the respective minimax squared risks for $t$. Write $Q_0,Q_\kappa$ for the corresponding infima over linear estimates on finitely many coordinates, so
\[
 Q_k=\inf_{w\cdot v=1} L_k(\|w\|_2,B(w))^2,\qquad
                  B(w)=\sup_{b\in K}|w\cdot b| .
\]
An intercept cannot help by symmetry. Assume that for arbitrarily large $t$ some $b\in K$ satisfies $tv+b\in H$. This holds automatically in finite dimension.

\begin{maintheorem}\label{th:general}
If $v\notin H$ then $0<C_{\rm f}<Q_0<C_{\rm a}<Q_\kappa$. If $v\in H$, put
\[
 \tau=\max\{s\ge0:sv\in K\},\qquad
 \rho=\sup_{b\in K\cap H}\frac{|\pair{v}{b}|}{\|v\|_2^2}.
\]
When $\rho>\tau$ the same strict inequalities hold. When $\rho=\tau$,
\[
 C_{\rm f}=Q_0=\|v\|_2^{-2}+\tau^2,\qquad
 C_{\rm a}=Q_\kappa=\|v\|_2^{-2}+2\kappa\tau/\|v\|_2+\tau^2 .
\]
\end{maintheorem}

In finite dimension the equality $\rho=\tau$ says that the orthogonal projection of the nuisance set onto the signal line lies in the set. A Euclidean ball satisfies it. A tilted ellipsoid with signal direction other than a principal axis gives strict inequalities. In the latter case every perturbation attaining the largest projected error has a nonzero component orthogonal to the signal.

\begin{proof}\phantomsection\label{pr:general}
The compactness and uniform prior argument of Lemma~\ref{lem:finite} through the paragraph preceding \eqref{eq:contraction} applies verbatim, taking one coordinate divided by its nonzero $v$ entry as anchor. Thus we may use equivariant rules based on finite contrasts. A nonzero target with finite energy gives positivity by Gaussian translation. The separation argument of Section~\ref{sec:quad} also applies, with $\int w\,d\nu$ replaced by $w\cdot v$. It gives
\begin{equation}\label{eq:seqdual}
       Q_k=\max_{\substack{g=tv+b\in H\\b\in K}}
                   t^2/D_k(\|g\|_2)^2
\end{equation}
whenever $v\notin H$ or $Q_k>\|v\|_2^{-2}$. Indeed the exceptional possibility $\beta=0$ in that argument would require $\sqrt{Q_k}\,v$ to be in the Hilbert unit ball.

Suppose first that $v\in H$. Perturbations $\pm \tau v$ chosen equiprobably and independently give an equivariant risk lower bound $\|v\|_2^{-2}+\tau^2$. For the adaptive lower bound take their sign to equal that of $\pair{W}{v}$. In both cases all contrasts are independent of the error of the orthogonal projection onto $v$, which has mean zero. These bounds follow even for finite-coordinate equivariant rules by decomposing them into this projection and a function of orthogonal noise. If $\rho=\tau$, every finite energy $g=tv+b$ satisfies $|t|\le\|g\|_2/\|v\|_2+\tau$. Hence \eqref{eq:seqdual} or the exceptional bound proves both equalities.

If $\rho>\tau$, choose $b\in K\cap H$ with $\pair{v}{b}<0$. For sufficiently large $t$ we have $t^2/(1+\|tv+b\|_2^2)>\|v\|_2^{-2}$. Thus \eqref{eq:seqdual} applies to both $k$. From now on allow also $v\notin H$.

\paragraph{A bounded correction.}
Take a minimizing sequence $w_j$ for $Q_k$. Both $\|w_j\|_2$ and $B(w_j)$ are bounded, say by $B_0$. Pass to a weak limit $w$ in $H$. It is nonzero, since a finite energy $g$ with $t>B_0+1$ gives $\pair{w_j}{g}\ge t-B_0$. There is a finite contrast $z$ with $z\cdot v=0$, $\|z\|_2=1$ and $\pair{w_j}{z}\ge\rho_0>0$ eventually. In fact the only possible obstruction is $v\in H$ and $w=v/\|v\|_2^2$, by testing pairs of coordinates. In that case $\liminf B(w_j)\ge\rho$. Take a maximizing pair $(t,g)$ in \eqref{eq:seqdual} with $t>0$. Equality must hold in the limit in
\[
 t\le \pair{w_j}{g}+B(w_j)\le
       \|w_j\|_2\|g\|_2+B(w_j)
       \le L_k(\|w_j\|_2,B(w_j))D_k(\|g\|_2).
\]
If $g\ne0$, equality in Cauchy--Schwarz in the limit forces $g$ parallel to $v$ by weak lower semicontinuity. In either case $b=g-tv$ is parallel to $v$, so $\lim B(w_j)=-\pair{w}{b}\le\tau$, a contradiction.

Write $W(h)$ for the Gaussian series with coefficients $h$. For each admissible law the error of the linear rule and the observed contrast have the form
\[
               X_j+b_j,\quad Z+u,\qquad
    X_j=W(w_j),\quad Z=W(z),\quad |b_j|\le B_0,\quad |u|\le B(z)=M_0 .
\]
The two shifts may depend on both Gaussian variables. We claim that for a fixed sufficiently large $T_0$ and some $\epsilon>0$,
\begin{equation}\label{eq:tail}
        \E[(X_j+b_j)\one_{\{Z+u>T_0\}}]\ge\epsilon
\end{equation}
uniformly. The left hand side is at least
\[
 \E[(X_j-B_0)_+\one_{\{Z>T_0+M_0\}}]
       -\E[(B_0-X_j)_+\one_{\{Z>T_0-M_0\}}].
\]
Conditionally on $Z=y>0$, $X_j$ has mean at least $\rho_0 y$ and variance at most $B_0^2$. The first term is at least $(\rho_0(T_0+M_0)-B_0)\Prob(Z>T_0+M_0)$. For large $T_0$ the second is at most
$C\exp(-c_1(T_0-M_0)^2)\Prob(Z>T_0-M_0)$ for some $c_1>0$, by the conditional Gaussian lower tail. The first dominates for sufficiently large $T_0$. Subtracting $\epsilon\one_{\{Z+u>T_0\}}$ from the rule improves its risk by at least $\epsilon^2$. The same argument works with a continuous ramp supported above $T_0$ and equal to one above $T_0+1$, using $T_0+1+M_0$ for the first bound. This avoids any condition on atoms of the observed contrast. Truncating the linear contrast relative to the anchor costs arbitrarily little uniformly. Thus $C_{\rm f}<Q_0$ and $C_{\rm a}<Q_\kappa$.

\paragraph{Hiding a Gaussian coordinate.}
Fix $g=tv+b\in H$ of norm $\alpha>0$. Let $Z=W(g/\alpha)$, and use the perturbation $u b$ at zero target, with $|u|\le1$ chosen using $Z$ and independent randomization. By equivariance the error is the estimate applied to $W+ug$ minus $ut$. The orthogonal noise is independent of $(Z,u)$, so
\begin{equation}\label{eq:hidden}
      C_{\rm a}\ge t^2\E\Var(u\mid Y),\qquad Y=Z+\alpha u .
\end{equation}
We show that the last conditional variance in expectation can be made strictly larger than $1/(1+\alpha^2)$ for every $\alpha>0$.

For $0<\alpha\le1.1$ take $u=\pm1$ with $\Prob(u=1\mid Z)=(1-\tanh(\alpha Z))/2$. Dividing the two weighted normal densities at $Y$ gives
\[
    \E[u\mid Y]=\tanh(\alpha^2)\tanh(\alpha Y),\qquad
    \E Y^2=1+\alpha^2-2\alpha^2\E[\cosh(\alpha Z)^{-2}]\le1 .
\]
The second formula uses integration by parts and $\cosh x\le e^{x^2/2}$, which gives $\E[\cosh(\alpha Z)^{-2}]\ge(1+2\alpha^2)^{-1/2}$. The function $x\mapsto\tanh^2\sqrt{x}$ is concave on $[0,\infty)$ since its derivative at $x=y^2$ is $(\tanh y/y)\cosh^{-2}y$. Thus
\[
   \E(\E[u\mid Y])^2\le\tanh^2(\alpha^2)\tanh^2\alpha
                                             <\frac{\alpha^2}{1+\alpha^2}.
\]
For the last inequality on $(0,0.9]$ use $\tanh(0.81)<1/\sqrt{1.81}$. For $0.9\le\alpha\le1.1$, the function $\tanh x/x$ decreases and we have $\tanh(1.21)\tanh(0.9)/0.9<1/\sqrt{2.21}$.

For $\alpha\ge1.1$ set $b_0=8\alpha/5$. For $\alpha\ge\sqrt2$ we can increase $b_0$ to $39\alpha/20$. Write $\phi$ for the standard normal density.
For $\alpha<z\le b_0$, send $Z=z$ to $Y=z-\alpha$. Write $w=2\alpha-z$. Send a fraction
\begin{equation}\label{eq:fraction}
                \frac{z\phi(z)}{w\phi(w)}
\end{equation}
of the mass at $Z=-w$ to the same $Y$. Use reflection for negative $z$. The fraction is at most one. Indeed with $p=(z-\alpha)/\alpha\le19/20$ this asks that
$\log((1+p)/(1-p))\le2\alpha^2p$, which follows by monotonicity of the quotient by $p$, $\log4<2(1.1)^2(3/5)$ and $\log39<3.8$, using the respective cutoffs. Send the remaining mass in $[-\alpha,\alpha]$ to zero, and leave $|Z|>b_0$ unchanged. Every displacement has size at most $\alpha$. The two branches in \eqref{eq:fraction} have equal absolute Jacobians, and their first moments cancel. The residual mass sent to zero is symmetric. Thus
\begin{equation}\label{eq:hide}
  C_{\rm a}\ \ge\ \frac{t^2}{\alpha^2}
       \E\big[Z^2\one_{\{|Z|\le b_0\}}\big].
\end{equation}
Indeed $\Var(u\mid Y)=\Var(Z\mid Y)/\alpha^2$.

Take a maximizing pair for $Q_0$ in \eqref{eq:seqdual} with $t>0$. Its norm $\alpha$ is positive. Indeed if the signal were zero we could mix the pair with a finite energy pair of larger positive target. The numerator would increase to first order and the denominator only to second order. For $\alpha\ge1.1$ we have
\[
    \E[Z^2\one_{\{|Z|>b_0\}}]
       \le 2(b_0+1/b_0)\phi(b_0)<\frac1{1+\alpha^2}.
\]
The last inequality follows at $1.1$ for $b_0=8\alpha/5$ by substitution. Thereafter the product of the middle expression with $1+\alpha^2$ decreases by differentiation. This proves $C_{\rm a}>t^2/(1+\alpha^2)=Q_0$ for large $\alpha$ by \eqref{eq:hide}, and the binary construction gives the same conclusion for smaller $\alpha$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:order}]\phantomsection\label{pr:order}
Take an orthonormal basis by applying Gram--Schmidt to the countable test list of Lemma~\ref{lem:finite}, dense on each compact interval. The coordinates of the constant function one define $v$, and the images of $x^r F$ define a compact symmetric convex $K$. The sequence $v$ is outside $\ell^2$, since otherwise its representing function would equal one on each bounded interval. Signals $t\chi_R$ constructed in Section~\ref{sec:local} give finite energy for arbitrarily large $t$. Approximation on compact intervals preserves the infima for linear rules, with normalization restored by the anchor. Thus Theorem~\ref{th:general} proves \eqref{eq:chain}. The quadratic limits follow from Section~\ref{sec:upper} and Lemma~\ref{lem:project}.
\end{proof}

\begin{proposition}\label{prop:pair}
For \eqref{eq:seq} the adaptive constant also has the following representation. Take random pairs $w_1,w_2$ of noise sequences, a real $s$ and $0\le p\le1$ satisfying
\begin{equation}\label{eq:pair}
      \E[p\delta_{w_1}+(1-p)\delta_{w_2}]=\gamma,\qquad
                      w_1-w_2-sv\in 2K .
\end{equation}
Then
\[
 C_{\rm a}=\max \E[p(1-p)s^2]
      =\inf_h \int h^2\,d\gamma ,
\]
where $h$ runs over nonnegative measurable functions with $h(w_1)+h(w_2)\ge |s|$ whenever $w_1-w_2-sv\in2K$ on a common set of full $\gamma$ measure for the two endpoints.
\end{proposition}
\begin{proof}\phantomsection\label{pr:pair}
Write $w_1-w_2-sv=2b$. Given the pair choose $w_1$ with probability $p$ and perturb it by $-b$, or choose $w_2$ and perturb it by $b$. The marginal is $\gamma$ and the perturbed observations differ by $sv$. Every equivariant estimate therefore pays at least $p(1-p)s^2$ conditionally.

Conversely take a maximizing law from the compactness argument of Lemma~\ref{lem:finite}. A maximum exists since the infimum of the continuous risks is upper semicontinuous. Condition on all observed contrasts at zero target. The remaining risk is the conditional variance of the anchor. Subtract its conditional mean and write $a$ for the resulting residual. In each conditional law, pair the positive and negative parts as follows. Let $\mu_+$ and $\mu_-$ be the restrictions of the law of the whole state $(W,b)$ to $a>0$ and $a<0$, respectively, and let $m_0=\int a\,d\mu_+=-\int a\,d\mu_-$. For $m_0>0$ form pairs with measure
\[
        \frac{a_1-a_2}{m_0}\,d\mu_+(1)d\mu_-(2),
             \qquad p=\frac{-a_2}{a_1-a_2}.
\]
Their weighted marginals are precisely $\mu_+$ and $\mu_-$. Assign the zero residuals to equal pairs. All members of a pair have the same contrasts, so the observations differ by $(a_1-a_2)v$. Their conditional mean residual is zero, and their contribution to the variance is $p(1-p)(a_1-a_2)^2$. Averaging proves attainment in \eqref{eq:pair}.

For any feasible $h$, $p h(w_1)^2+(1-p)h(w_2)^2\ge p(1-p)s^2$. Conversely an equivariant continuous rule $T$ on finitely many coordinates gives $h(w)=\max_{b\in K}|T(w+b)|$ satisfying the constraint. Its squared integral is the worst risk by measurable approximate maximization over a countable dense subset of $K$. Taking the infimum proves the formula.
\end{proof}

The freedom to choose $p$ preserves a conditional mean when the two residuals have different magnitudes. This is the feature of squared error behind the representation. For a related transport representation for binary classification under zero--one loss see Pydi and Jog \cite{pj}.

\begin{corollary}\label{cor:gap}
For infinite range the ratio $C_{\rm a}/Q_0$ exceeds $1.416$ when $r=1$ and $1.356$ when $r=2$. For any range a lower bound on $C_{\rm f}$, for each admissible pair of finite energy $\alpha^2$, is
\begin{equation}\label{eq:binary}
       C_{\rm f}\ \ge\
          t^2 e^{-\alpha^2/2}\E\big[1/\cosh(\alpha Z)\big],
                 \qquad Z\sim\N(0,1).
\end{equation}
\end{corollary}
\begin{proof}
For infinite range $s^{-r}g(s\,\cdot\,)$ is admissible for $s>0$ with target $s^{-r}t$. At a maximizing pair in \eqref{eq:dual} for $k=0$, $s^{2r}+\alpha^2/s$ therefore has a minimum at one, so $\alpha^2=2r$. Dilate that pair once more to give it norm $\sqrt2$. The squared target divided by the energy is multiplied by $r^{1/(2r+1)}$, since this ratio scales by $s$ under dilation. Thus \eqref{eq:hide} gives
\[
 \frac{C_{\rm a}}{Q_0}\ge
 (1+1/(2r))\,r^{1/(2r+1)}
   \big[1-2(b_0+1/b_0)\phi(b_0)\big],\qquad b_0=39\sqrt2/20 .
\]
The right sides exceed the asserted numbers. For \eqref{eq:binary} take the two signals $\pm g$ with equal probabilities and targets $\pm t$. The density of the informative coordinate relative to standard normal is $e^{-\alpha^2/2}\cosh(\alpha Z)$ and the posterior mean is $t\tanh(\alpha Z)$.
\end{proof}

\section{Quadratic constants and the two thresholds}\label{sec:values}

\begin{proof}[Proof of Theorem~\ref{th:quadratic}, continued]\phantomsection\label{pr:values}
For unrestricted range use the normalized weight proportional to
$G=(1-(x/l)^r)_+$, approximating it by smooth even functions on bounded intervals. Direct integration gives
\[
    s^2=\|w\|_{\HH}^2=A_r/l,\qquad b=B(w)=cl^r/(2r+1).
\]
Thus $b/s=y$ for the choice of $l$ in the theorem. Take the signal $g=tG$ with $t=cl^r$. It is admissible and
\[
        t=s\|g\|_{\HH}+b,\qquad
        \|g\|_{\HH}=2ry=\frac{1+ky}{k+y}.
\]
The last equality says that $(\|g\|_{\HH},1)$ is proportional to the gradient of $L_k$ at $(s,b)$. Consequently $t=L_k(s,b)D_k(\|g\|_{\HH})$ and \eqref{eq:dual} proves \eqref{eq:infinite}.

For finite $\lambda$, $D_0(a)=\sqrt{1+a^2}$. Normalize a nonzero target to one by writing $G=g/t$. Then
\begin{equation}\label{eq:norm}
  Q_0^{-1}=\inf_G\left\{\|G\|_{\HH}^2+
              c^{-2}\left\|\frac{1-G}{x^2}\right\|_\infty^2\right\}.
\end{equation}
The infimum runs over square integrable even real functions of Fourier support in $[-\lambda,\lambda]$ with $G(0)=1$. Indeed a quotient $(G-1)/x^2$ is bounded and has the same support restriction by the second derivative argument in \eqref{eq:contraction}. Conversely every admissible finite energy signal has this support. Write
\[
       G(x)=\int_0^\lambda u(s)\cos(sx)\,ds,\qquad
       \int_0^\lambda u(s)\,ds=1,\qquad
       \|G\|_{\HH}^2=\tfrac14\int_0^\lambda u^2 .
\]
The value of the quotient at zero bounds \eqref{eq:norm} from below by the minimum of
\begin{equation}\label{eq:moment}
      \frac14\left(\int u^2+c^{-2}\left(\int s^2u\right)^2\right).
\end{equation}
Solving the single constrained quadratic gives the unique minimizer
\begin{equation}\label{eq:polynomial}
    u(s)=A(1-d_0 s^2/\lambda^2),\qquad
    d_0=\frac{T}{3(1+T/5)},\qquad A=\frac1{\lambda(1-d_0/3)}.
\end{equation}
The minimum is $A/4$, proving the upper bound in \eqref{eq:fixed}. Since the maximum in \eqref{eq:dual} is attained, equality requires that this $u$ give its largest absolute quotient at zero.

\paragraph{Where the quotient is largest.}
Let $M_j=\int s^j u(s)\,ds$. We have $M_2>0$ and $M_4\ge0$ precisely when $d_0\le7/5$, or $T\le105/4$. If $M_4<0$, the expansion
\[
        \frac{1-G(x)}{x^2}=\frac{M_2}{2}-\frac{M_4 x^2}{24}+O(x^4)
\]
already proves strict inequality. If $d_0\le1$ the claim follows from $0\le1-\cos z\le z^2/2$.

Suppose now $1<d_0\le7/5$. The density in \eqref{eq:polynomial} changes sign once, from positive to negative. This makes any nonnegative decreasing weight preserve the nonnegativity of an integral $\int s^j u$ which is initially nonnegative, by comparison with the weight at the zero of $u$. The function
\[
              P(z)=\frac{z^2/2-1+\cos z}{z^4}
\]
is nonnegative and decreasing for $z>0$. Indeed $-z^5P'(z)=z^2+z\sin z-4+4\cos z$. The latter has value and derivative zero at zero and second derivative $2-2\cos z-z\sin z\ge0$ up to $2\pi$, using $\tan(z/2)\ge z/2$ up to $\pi$ and $\sin z\le0$ thereafter up to $2\pi$. Beyond $2\pi$ use $z^2-z-8>0$. It follows that
\[
          M_2 x^2/2-1+G(x)=x^4\int s^4u(s)P(sx)\,ds\ge0 .
\]
For $0<x\lambda\le2\pi$, $(1-\cos z)/z^2$ is nonnegative decreasing on the relevant interval, by monotonicity of $\sin(z/2)/(z/2)$. Apply the same argument with $j=2$ to get $1-G(x)\ge0$. For $y=\lambda x>2\pi$, integrate \eqref{eq:polynomial} to get
\[
        G(x)=\frac{(1-d_0)\sin y/y-2d_0\cos y/y^2+2d_0\sin y/y^3}
                         {1-d_0/3}.
\]
Its absolute value is less than one, since $(2/5)/(2\pi)+(14/5)/(2\pi)^2+(14/5)/(2\pi)^3<8/15$. This completes \eqref{eq:fixed}.

\paragraph{A different threshold under selection.}
For $k>0$ one has $D_k(a)\ge a$, with equality precisely for $a\ge1/k$, by the supporting line of $L_k$ at $(1,0)$. Every normalized signal as above satisfies $\|G\|_{\HH}\ge1/(2\sqrt\lambda)$ by Cauchy--Schwarz, with equality only for $u=1/\lambda$. Thus \eqref{eq:dual} gives $Q_k\le4\lambda$. To attain this bound one must take
\[
         G(x)=\frac{\sin(\lambda x)}{\lambda x},
       \qquad \frac{|t|}{2\sqrt\lambda}\ge\frac1k .
\]
For this $G$, $\|(1-G)/x^2\|_\infty=\lambda^2/6$ by averaging the cosine bound and taking $x\to0$. Hence $|t|\le6c/\lambda^2$ is necessary and sufficient for admissibility. The two conditions are compatible precisely for $T\le9k^2$. Attainment in \eqref{eq:dual} now proves \eqref{eq:adaptive}.
\end{proof}

\section{A nonlinear estimate with two spectral averages}\label{sec:clip}

We give an explicit improvement for infinite range. It requires one contrast and no estimate of the spot covariance. The improvement guaranteed here is small. The much larger ratios in Corollary~\ref{cor:gap} concern a change in the error model.

Use $l,y,A_r$ from Theorem~\ref{th:quadratic} with $k=0$ or $\kappa$ as appropriate. Let $w$ be the normalized weight proportional to $(1-(x/l)^r)_+$ and let $w_0$ be constant on $[0,l]$, zero outside, with integral one under $\nu$. Put
\[
 s=\sqrt{A_r/l},\quad b=1/\sqrt{2r+2},\quad a=\sqrt{1-b^2},
 \qquad y_0=y(2r+1)/(r+1).
\]
For $L>0$ write $[u]_L=\max(-L,\min(u,L))$. In white noise use
\begin{equation}\label{eq:clip}
           Z(w_0)+[Z(w)-Z(w_0)]_{sL}.
\end{equation}

\begin{maintheorem}\label{th:clip}
In the fixed problem take $L=y_0$. In the adaptive problem take $L=3b$ for $r=1$ and $L=4b$ for $r=2$. There are deterministic estimates on the grid, computable in $O(n\log n)$ time and $O(n)$ space, with
\[
   \limsup_n m\sup\E(\widehat V-V)^2\le
   \begin{cases}
      (1-0.0013)Q_0 &\text{in the fixed problems},\\
      (1-10^{-5})Q_\kappa &\text{in the adaptive problem for } r=1,\\
      (1-3\cdot10^{-7})Q_\kappa &\text{in the adaptive problem for } r=2 .
   \end{cases}
\]
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:clip}
In units of $s$ the centred Gaussian parts of the flat average and contrast are independent $A\sim\N(0,a^2)$ and $Z_1\sim\N(0,b^2)$, since $\pair{w_0}{w-w_0}_{\HH}=0$. The largest absolute biases of the flat and weighted averages in these units are $y_0$ and $y$ respectively.

For fixed perturbations the noise $A$ is independent of the contrast and has mean zero. The correction to the flat average estimates its negative bias, which lies in $[-y_0,y_0]$. Projection onto this interval improves mean squared error by at least the expected squared distance of the observed contrast to the interval. That distance in expectation after squaring is minimized at zero contrast mean by symmetry and convexity. The fractional improvement relative to $Q_0$ is therefore at least
\begin{equation}\label{eq:fixedgain}
          \frac{2b^2}{1+y^2}\big((1+u^2)\Phi(-u)-u\phi(u)\big),
          \qquad u=y_0/b ,
\end{equation}
by integration of the Gaussian tail, where $\Phi$ is the standard normal distribution function. This exceeds $0.0013$ in each case.

\paragraph{The worst choice after observing the noise.}
The map $(x_0,x_1)\mapsto x_0+[x_1-x_0]_L$ is nondecreasing in both arguments. Since the two weights are nonnegative, the two maximal biases can occur simultaneously, and likewise the two minimal ones. Thus for every realization the largest squared error is the larger of the squares of
\[
          A+y_0+[Z_1-D]_L,\qquad A-y_0+[Z_1+D]_L,\qquad D=y_0-y .
\]
The constant perturbations $F=\pm c$ attain the endpoints. At $z=bt$, $t\ge0$, set
\[
     M=\tfrac12([z-D]_L+[z+D]_L),\qquad
     H=y_0+\tfrac12([z-D]_L-[z+D]_L).
\]
Here $H\ge y$. Write $f(x)=\E|A+x|=2a\phi(x/a)+x(2\Phi(x/a)-1)$. The larger squared error is $(|A+M|+H)^2$. For the linear rule it is $(|A+z|+y)^2$. Averaging over $A$ and using symmetry, the change in risk divided by $s^2$ is the single integral
\begin{equation}\label{eq:gain}
     \int_0^\infty 2\phi(t)\big\{M^2-z^2+H^2-y^2+
                                    2H f(M)-2y f(z)\big\}\,dt .
\end{equation}

For reproducibility we give enclosures and details of the numerical inequality. Negate \eqref{eq:gain} and divide by $1+2\kappa y+y^2$. The resulting fractional improvements lie in
\[
       [1.652,1.656]\cdot10^{-5}\quad(r=1),\qquad
       [3.42,3.83]\cdot10^{-7}\quad(r=2).
\]
The integrand vanishes through $(L-D)/b$. Split at $(L+D)/b$ and stop at $12$. The omitted absolute integral is below $10^{-24}$ by the bound $100(1+t^2)\phi(t)$ there. On each of the two nonzero pieces apply composite Simpson quadrature with $8192$ equal subintervals. Its total absolute error is at most
\[
                 \frac{12}{180}(12/8192)^4\,10^5.
\]
Indeed the fourth derivative is bounded by $10^5$ on each closed piece using the one-sided derivatives at the ends. The affine arguments there have absolute values at most six and slopes at most one. The derivatives of $\phi$ through order four are bounded by two by Fourier inversion and Gaussian absolute moments. Also $f'=2\Phi(x/a)-1$ and $f''=2\phi(x/a)/a$, so $f$ and its derivatives through order four are bounded by eight on these arguments. Leibniz's formula gives the stated bound.

For the quadrature sums use the bounds
$3.141592653589792<\pi<3.141592653589794$. Evaluate $e^x$ and
$\sum_{j\ge0}x^j/(2j+1)!!$ by Horner evaluation of the first 300 terms, adding $[0,10^{-49}]$ for the remainder. All inputs lie in $[0,73]$, and $2\cdot73^{300}/300!<10^{-50}$. Use reciprocals for negative exponents and
\[
        2\Phi(w)-1=2w\phi(w)\sum_{j\ge0}\frac{w^{2j}}{(2j+1)!!}.
\]
Outward rounding to the adjacent binary64 numbers after each arithmetic operation and square root, with pairwise addition of the Simpson terms, gives the displayed enclosures including the error bounds. The same series verify \eqref{eq:fixedgain}.

\paragraph{Grid implementation.}
On each block of Section~\ref{sec:upper} retain the modes $x_j<l$. Form two weighted averages of
\[
                  (Y_j^s)^2-\one_{\{r=2\}} c a_j^2
\]
using equal weights and weights proportional to $1-(x_j/l)^r$. Multiply each average by the block's proportion of the returns. Call the results $P_b,T_b$ and write $P=\sum P_b$, $T=\sum T_b$. For large $n$ every block has retained modes. The estimate is
\begin{equation}\label{eq:impl}
 P+\frac{1}{\sqrt m}\E_G\left[
       \sqrt m(T-P)+G\sqrt{\left(s^2 b^2-m\sum_j(T_j-P_j)^2\right)_+}
                                  \right]_{sL},
\end{equation}
where the subscripted brackets mean clipping \emph{before} expectation, the sum runs over blocks and $G$ is standard normal. Two normal distribution function values and densities evaluate this mean. Fast sine transforms give the stated complexity.

We verify the approximation in this implementation. The two weights are piecewise smooth with bounded variation and compact support. The diagonal argument of Lemma~\ref{lem:fluct} uses the cosine sum bound $C\min(J,1/\dist(k/N,\mathbb Z))$ by summation by parts. Its total error after scaling is $O(K\log(m)/\sqrt m)=o(1)$. Normalization by the discrete mass changes each weight by a relative $O(1/J)$ with the same negligible total cost. The perturbation bounds for infinite range use only interval masses in \eqref{eq:energy}. In the conditional Gaussian or martingale case the centred quadratic bound still applies, and the compressed errors have operator bound $\eta^2 I$ before centring. Hence Lemma~\ref{lem:noise} holds for these tests, with the discrete centring converging to the same shift by Riemann sums. For the contrast the compensator involving $V_b$ vanishes because its integral is zero. The proof of \eqref{eq:pilot} therefore applies directly to $\sqrt m(T_b-P_b)$ without a pilot estimate. Only the variance of this contrast is needed on averaging over the added Gaussian, since the anchor enters linearly. Thus the upper bound of Section~\ref{sec:upper} implements \eqref{eq:clip} and proves the theorem.
\end{proof}

\begin{table}[!ht]
\centering
\begin{tabular}{@{}lcccc@{}}
\toprule
Unit scale, infinite range & $C_{\rm f}$ & $Q_0$ & $C_{\rm a}$ & $Q_\kappa$\\
\midrule
Unknown covariance & $(2.45,3.302)$ & $3.3053$ & $(4.48,5.086)$ & $5.0856$\\
Known error law & $(5.05,5.942)$ & $5.9491$ & $(8.42,10.222)$ & $10.2217$\\
\bottomrule
\end{tabular}
\caption{Mean squared error constants for $\eta=1$. Quadratic constants are rounded. The intervals are bounds, using \eqref{eq:binary} at $\alpha=1$, Corollary~\ref{cor:gap} and Theorem~\ref{th:clip}. The two rows use different sample size powers.}\label{tab:numbers}
\end{table}

For the fixed lower endpoints in Table~\ref{tab:numbers}, dilating the maximizing pair at $k=0$ to norm one gives $t^2/Q_0=(1+1/(2r))(2r)^{1/(2r+1)}$. One can bound $\E[1/\cosh Z]$ from below by the right endpoint sum of $2\phi(x)/\cosh x$ on $[0,6]$ with mesh $10^{-4}$, since the integrand decreases.

\begin{question}
For $r=2$ and $\lambda=\infty$, what is the least favourable joint distribution of the perturbation and the white noise in \eqref{eq:bounded}? The construction in \eqref{eq:hide} uses one Gaussian coordinate. A perturbation can use the entire noise path while respecting the pointwise bound. Determining its optimal use would evaluate the unrestricted adaptive constant.
\end{question}

\end{document}

%% file: manuscript-style.tex
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]